\documentclass[11pt]{article}
\usepackage[a4paper,margin=26mm,top=23mm,bottom=25mm]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[unicode,hidelinks]{hyperref}
\hypersetup{pdftitle={Sign alternation and ratio limits of Kimberling's reciprocal floor series},pdfauthor={WENTAO TAN}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}

\title{Sign alternation and ratio limits of\\Kimberling's reciprocal floor series}
\author{\href{https://orcid.org/0009-0005-3343-1696}{WENTAO TAN}}
\date{}
\begin{document}
\maketitle
\begin{abstract}
Let \(c_n(r)\) be the coefficients of the reciprocal of the generating
function of \(\lfloor(n+1)r\rfloor\).
For \(r=M+\alpha\) with integer part \(M\), the fractional parts that
give strict sign alternation for infinitely many \(M\) are exactly
\(1/4\) and \(1-1/(2k)\), \(k\ge1\).
The closures of the admissible sets approach these points and their
accumulation point \(1\) at sharp Hausdorff order \(M^{-1}\).
For \(5/2\le r<8/3\) we give the complete interval classification,
which has infinitely many components. For every rational \(r\ge1\)
we give a terminating sign test using a factorization property of the
periodic jump polynomial. Finite sign certificates also suffice for
irrational slopes with infinitely many lower approximants of error
less than the inverse sixth power of their denominator.
For every real \(r\ge1\) we characterize convergence of successive
coefficient ratios by the nearest zeros of the original series.
A continued-fraction argument excludes a ratio limit in the absence
of an interior zero. The criterion is decidable by real algebraic
root isolation at rational slopes. At \(r=M+1/q\) an even \(q\) gives
a negative algebraic limit, whereas an odd \(q\ge3\) gives every real
number as a subsequential limit.
\end{abstract}

\section{Introduction}
For \(r\ge1\) write
\[
 F_r(x)=\sum_{n\ge0}\lfloor(n+1)r\rfloor x^n,\qquad
 \frac{1}{F_r(x)}=\sum_{n\ge0}c_n(r)x^n .
\]
Kimberling asked which parameters give alternating signs and when the
successive coefficient ratio converges \cite{kimberling,MO1,MO2}.
We use strict alternation, meaning \((-1)^n c_n(r)>0\) for every
\(n\ge0\). A finite ratio limit means that \(c_n(r)\ne0\) for all
sufficiently large \(n\) and \(c_{n+1}(r)/c_n(r)\) converges in
\(\mathbb R\).

Tan \cite{tan} established the limiting ratio on \([3/2,5/3)\)
and exhibited a four-cycle at \(5/3\). Long \cite{long} classified
strict alternation on \([1,2)\), proved ratio convergence on the
admissible intervals, and gave obstructions and persistent examples
for larger integer parts. These results leave two distinct problems:
classifying strict alternation for each integer part \(M\ge2\), and
determining the ratio limit at the excluded parameters of \([1,2)\).

Theorem~\ref{thm:localization} treats the first problem in the limit
of large integer part. A parity defect in the jumps gives an explicit
coefficient of the wrong sign. Near each surviving fraction, a
uniform estimate on the pole and on the remaining Laurent coefficients
gives an interval of the same order as the exclusion bound.
Theorem~\ref{thm:two-cells} classifies the entire interval
\([5/2,8/3)\) at \(M=2\). Theorem~\ref{thm:rationalsigns} gives a
finite strict-sign test for every rational slope, using the internal
symmetry of its jump word to control equimodular poles.
Theorem~\ref{thm:radial} gives a further necessary condition for every
irrational admissible slope, regardless of the integer part: a negative
real zero of \(F_r\) must occur on its first zero circle inside the unit disk.

For the second problem Theorem~\ref{thm:poles} gives a necessary and
sufficient condition on \(F_r\), including irrational \(r\in[1,2)\).
Corollary~\ref{cor:allslopes} extends it to all real \(r\ge1\).
The step specific to floor series is Theorem~\ref{thm:boundary}.
If there is no interior zero, an integer-coefficient argument leaves
\(-1\) as the only difficult possibility. We exclude it by sampling
the signed jumps at continued-fraction denominators and estimating
their Laplace transforms. Among the consequences are an explicit
interval of excluded parameters with divergent ratios and the
transcendence of the limiting ratio at the golden ratio.
Theorem~\ref{thm:oscillation} gives the full set of finite ratio
accumulation points on an infinite family.

\section{Localization as the integer part increases}\label{sec:localization}

Write \(r=M+\alpha\), where \(M\ge1\) is an integer and
\(0\le\alpha<1\). Put \(C(z)=(1+z)^2\) and
\[
 A_{M,\alpha}(z)=\frac{1}{F_{M+\alpha}(-z)}
       =\sum_{n\ge0}a_n(M,\alpha)z^n.
\]
The set of admissible fractional parts is
\[
 S_M=\{\alpha\in[0,1):a_n(M,\alpha)>0\text{ for all }n\ge0\}.
\]
The limiting set in the closed unit interval is
\[
 E=\{1/4\}\ \cup\ \{1-1/(2k):k\ge1\}\ \cup\ \{1\}.
\]
The point \(1\) records accumulation at the next integer.

\begin{theorem}\label{thm:localization}
For each fixed \(\alpha\in[0,1)\), the following are equivalent:
\[
 \alpha\in S_M\ \hbox{for infinitely many }M,\qquad
 \alpha\in S_M\ \hbox{for every }M,\qquad
 \alpha\in E.
\]
For every \(M\ge1\) and \(\alpha\in S_M\), there is an \(e\in E\) such that
\[
            0\le\alpha-e\le\frac{5}{3M}.
\]
For every fixed \(e\in E\setminus\{1\}\), there are \(h_e>0\) and an
integer \(M_e\) such that
\[
            [e,e+h_e/M]\subset S_M\qquad(M\ge M_e).
\]
In particular there are absolute constants \(h>0\) and \(M_0\) such that
the Hausdorff distance in \([0,1]\) satisfies
\[
     \frac{h}{M}\le d_{\rm H}(\overline{S_M},E)
                \le\frac{5}{3M}\qquad(M\ge M_0).
\]
\end{theorem}

\subsection{A finite obstruction}

Put \(f_j=\lfloor j\alpha\rfloor\) for \(j\ge0\), and let
\(d_j=f_j-f_{j-1}\) for \(j\ge1\). The series
\(H_\alpha=C(z)\sum_{n\ge0} f_{n+1}(-z)^n\) has zero constant term.
Each other coefficient has absolute value at most one, since for degree
\(n\ge1\) it is \((-1)^n(d_{n+1}-d_n)\).
The integer part separates exactly:
\begin{equation}\label{eq:loc-resolvent}
 A_{M,\alpha}=\frac{C}{M+H_\alpha}.
\end{equation}
Write \(\Delta u_j=u_j-u_{j-1}\).

\begin{lemma}\label{lem:loc-jump}
Suppose \(t\ge4\). If \(\alpha<1/2\), \(t\) is odd, and \(d_t=1\),
then \(a_t(M,\alpha)<0\) for \(M\ge2(t-1)\).
If \(\alpha>1/2\), \(t\) is even, and \(d_t=0\), the same conclusion holds.
\end{lemma}

\begin{proof}
Expanding \eqref{eq:loc-resolvent} in powers of \(H_\alpha/M\) gives
\[
 M^2a_t=-(-1)^t\Delta^3d_{t+1}+\mathcal E_t,\qquad
 |\mathcal E_t|
   \le 4\big[(1+1/M)^{t-1}-1\big].
\]
Indeed, the linear term comes from \(-C^2\sum f_{n+1}(-z)^n\).
The absolute coefficients of \(H_\alpha^j\) are bounded coefficientwise
by those of \((z/(1-z))^j\), so
\(\lvert[z^t]CH_\alpha^j\rvert\le4\binom{t-1}{j-1}\)
for \(1\le j\le t\). The binomial theorem bounds the terms \(j\ge2\).
For \(\alpha<1/2\) the ones of \(d\) are isolated. At such a one,
\(\Delta^3d_{t+1}=-3-d_{t-2}\). For \(\alpha>1/2\) the zeros are
isolated. Applying the same calculation to \(1-d\) at a zero of \(d\)
gives \(\Delta^3d_{t+1}=3+(1-d_{t-2})\). With the stated parities
the linear term is at most \(-3\). The error is at most
\(4(\exp(1/2)-1)<3\).
\end{proof}

We use the finite exclusions in Section~7 of \cite{long}. They say that
every \(\alpha\in S_M\) belongs either to \([1/4,1/3)\), or to
\([1/2,1)\) with \(d=\lfloor(1-\alpha)^{-1}\rfloor\) even.
More explicitly, \(a_3=0\) on \([0,1/4)\),
\(a_3=-3/M^2\) on \([1/3,1/2)\), and in an odd \(d\) cell the obstruction is
\[
 a_{d+1}=\frac{(M+1)^2}{M^{d+2}}-\frac3{M^2}-\frac2{M^3}<0.
\]

In the lower range write \(\alpha^{-1}=4-u\), \(0\le u<1\).
The ones in \(d_j\) occur at \(j=\lceil k/\alpha\rceil\), \(k\ge1\).
If \(u>0\), take \(k=\lceil1/u\rceil\).
Since \(1\le ku<2\), the jump index \(t=4k-1\) is odd.
Lemma~\ref{lem:loc-jump} forces
\[
 M<8\lceil1/u\rceil-4<8/u+4.
\]
Hence \(M(\alpha-1/4)<(8+4u)/(4(4-u))\le1\).
In the upper range put \((1-\alpha)^{-1}=d+v\), \(0\le v<1\),
with \(d\ge2\) even. The zeros of \(d_j\) occur at
\(j=\lfloor k/(1-\alpha)\rfloor+1\), \(k\ge0\); this follows by
differencing \(\lceil j(1-\alpha)\rceil=j-\lfloor j\alpha\rfloor\).
For \(v>0\) take \(k=\lceil1/v\rceil\). The index \(t=dk+2\) is
even, and the lemma forces \(M<2d\lceil1/v\rceil+2<2d/v+2d+2\).
With \(e=1-1/d\),
\begin{equation}\label{eq:loc-upper}
 M(\alpha-e)<
 \frac{2[d+(d+1)v]}{d(d+v)}
 \le\frac{4d+2}{d(d+1)}\le\frac53.
\end{equation}
The cases \(u=0\) and \(v=0\) are the centers \(e\in E\).

\subsection{A right-hand interval of order \texorpdfstring{\(M^{-1}\)}{1/M}}

Fix \(e\in E\setminus\{1\}\). Use \((s,b)=(1,2k)\) for \(e=1-1/(2k)\),
and \((s,b)=(3,4)\) for \(e=1/4\). All constants in this subsection
may depend on \((s,b)\). At the center, summing the rational series
gives the expression from Proposition~6 of \cite{long}:
\begin{equation}\label{eq:loc-center}
 A_0(z):=A_{M,e}(z)=\frac{C(z)(1-z^b)}{Q_0(z)},\qquad
 Q_0(z)=M(1-z^b)-z^s-z^b.
\end{equation}
For clarity, the center gives strict positivity for every \(M\).
Indeed,
\[
 \frac{1-z^b}{Q_0}=\frac1M\left(1+\frac{z^s+z^b}{Q_0}\right).
\]
The geometric expansion of \(1/Q_0\) has nonnegative coefficients
and includes every nonnegative multiple of \(s\) with positive
coefficient. The degrees \(0,1,2\) of \(C\) fill the intervening
residue classes since \(s=1\) or \(3\).

For each \(\zeta^b=1\), \(Q_0\) has a simple root
\[
 z_\zeta=\zeta\left(1-\frac{1+\zeta^s}{bM}+O(M^{-2})\right)
\]
for large \(M\). This follows by the analytic implicit function theorem
at a simple root of \(1-z^b\), with parameter \(1/M\).
The root \(\rho_0=z_1\) is real and positive. Since \(\gcd(s,b)=1\),
we can fix
\[
 \max_{\zeta^b=1,\ \zeta\ne1}\frac{1+\operatorname{Re}(\zeta^s)}{b}
       <\beta<\frac{2}{b},\qquad R=1-\frac{\beta}{M}.
\]
For large \(M\), only \(\rho_0\) is inside the circle of radius \(R\).
Every root is separated radially from that circle by at least \(c/M\)
for a constant \(c>0\). The distinct roots are separated from one
another by a fixed positive distance.

We need a coefficient bound on the annular Laurent expansion at that
circle. For a Laurent series \(V=\sum_{j\in\mathbb Z}v_jz^j\) put
\[
 \|V\|_{1,R}=\sum_j|v_j|R^j,\qquad
 \|V\|_{\infty,R}=\sup_j |v_j|R^j .
\]
The latter is a norm on coefficient sequences and differs from the
supremum of the function on the circle. Weighted convolution gives
\(\|UV\|_{\infty,R}\le\|U\|_{1,R}\|V\|_{\infty,R}\);
the \(1\)-norm is submultiplicative. On the annulus through \(|z|=R\),
\begin{equation}\label{eq:loc-center-norm}
 \|A_0\|_{1,R}\le B/M,\qquad
 |[z^n]_{\rm ann} A_0|R^n\le B/M^2\quad (n\ge3)
\end{equation}
for a fixed \(B\). To see this, divide the two polynomials in
\eqref{eq:loc-center}. The polynomial part has degree at most two and
coefficients \(O(M^{-1})\), as follows by division by \(Q_0/M\).
The remaining terms have the form \(K_\zeta/(1-z/z_\zeta)\), with
\[
 K_\zeta=-\frac{C(z_\zeta)(1-z_\zeta^b)}
                       {z_\zeta Q'_0(z_\zeta)}=O(M^{-2}).
\]
Here \(1-z_\zeta^b=(z_\zeta^s+z_\zeta^b)/M\) and
\(|Q'_0(z_\zeta)|\) has order \(M\). A canceled root contributes zero.
Expand the inner pole in negative degrees and each outer pole in
nonnegative degrees. The radial gaps give \(O(M)\) for the \(1\)-norm
of each geometric factor and at most one for its weighted absolute
coefficient in each degree. This proves \eqref{eq:loc-center-norm}.

Let \(T\ge1\) be a constant to be chosen. Take \(N=\lfloor TM\rfloor\) and
\[
        0\le\delta=\alpha-e\le\frac{1}{2b(T+1)M}.
\]
The floors \(\lfloor(n+1)\alpha\rfloor\) and \(\lfloor(n+1)e\rfloor\)
agree for \(0\le n<N\): the unperturbed fractional parts are on the
grid of step \(1/b\). For
\[
 U(z)=F_{M+\alpha}(-z)-F_{M+e}(-z)
\]
we thus have \(|[z^n]U|\le(1+(n+1)\delta)\mathbf1_{n\ge N}\).
There is a constant \(B_1\), independent of \(T,M\), such that
\begin{equation}\label{eq:loc-tail-norm}
 \|U\|_{1,R}\le B_1M\exp(-\beta T/2),\qquad
 \|U\|_{\infty,R}\le B_1\exp(-\beta T/2).
\end{equation}
For example, bound \(R^n\) by \(\exp(-\beta n/M)\), split this
exponential into two equal factors, and sum or maximize
\((1+(n+1)/M)\exp(-\beta n/(2M))\) on \(n\ge0\).

Choose \(T\) sufficiently large that
\(\|A_0U\|_{1,R}<1/2\). The absolute convergence of the bilateral Laurent
series allows inversion by the geometric series on \(|z|=R\). The identity
\[
 A_{M,\alpha}-A_0=-A_0^2U(1+A_0U)^{-1}
\]
and \eqref{eq:loc-center-norm}--\eqref{eq:loc-tail-norm} give
\[
 \|A_{M,\alpha}-A_0\|_{\infty,R}
 \le 2\|A_0\|_{1,R}^2\|U\|_{\infty,R}.
\]
Consequently, for a fixed \(B_2\) independent of all sufficiently
large \(T,M\),
\begin{equation}\label{eq:loc-annular}
       |[z^n]_{\rm ann} A_{M,\alpha}|
                         \le B_2M^{-2}R^{-n}\qquad(n\ge3).
\end{equation}

We next locate the inner pole and control its residue. On \(|z|=R\),
\(|A_0U|<1/2\), so Rouch\'e's theorem applied to \(F_{M+e}(-z)\)
and \(F_{M+\alpha}(-z)\) gives a single zero with multiplicity inside.
Define
\[
 Q_\alpha(z)=(1-z^b)C(z)F_{M+\alpha}(-z)
             =Q_0(z)+(1-z^b)C(z)U(z).
\]
Choose a fixed \(\gamma>0\) so small that
\(|z-\rho_0|\le\gamma/M\) lies inside \(|z|<R\) at distance at least
\(\gamma/M\) from its boundary. On that disk \(|1-z^b|=O(M^{-1})\).
By \eqref{eq:loc-tail-norm} the perturbation \(Q_\alpha-Q_0\)
therefore has supremum at most \(B_3\exp(-\beta T/2)\). On
\(|z-\rho_0|=\gamma/(2M)\), \(|Q_0|\) is bounded below by a positive
constant, by its factorization into the \(b\) roots. Increasing \(T\)
if necessary, Rouch\'e's theorem places the unique zero \(\eta\) in
this smaller disk. It is simple and real by uniqueness and conjugation.
There are constants \(c_1,c_2>0\) such that
\[
       c_1/M<1-\eta<c_2/M,\qquad R/\eta\ge1+c_1/M .
\]
Cauchy's derivative estimate on the larger disk gives
\(\lvert(Q_\alpha-Q_0)'(\eta)\rvert\le B_4M\exp(-\beta T/2)\).
As \(Q_0'(\eta)=-bM+O(1)\), the signed pole coefficient
\[
       K=-\frac{C(\eta)(1-\eta^b)}{\eta Q_\alpha'(\eta)}
\]
lies between two positive constant multiples of \(M^{-2}\) for
sufficiently large \(T,M\). In particular \(K\ge c_3/M^2\), where \(c_3\)
can be fixed independently of subsequent increases in \(T\).

Subtract \(K/(1-z/\eta)\) from \(A_{M,\alpha}\). The difference is
analytic on a neighborhood of the closed disk of radius \(R\). Since the
subtracted term has only negative Laurent degrees on the annulus through
that circle, \eqref{eq:loc-annular} yields
\[
       |a_n(M,\alpha)-K\eta^{-n}|\le B_2M^{-2}R^{-n}
           \qquad(n\ge3).
\]
The right-hand side is smaller than \(K\eta^{-n}\) once \(n\ge B_5M\),
where \(B_5\) can be fixed independently of \(T\) by the lower bound on
\(R/\eta\). Finally choose \(T>B_5+2\). In degrees \(n<N\) the
coefficients agree with those of \(A_0\) and so are positive.
This proves the asserted right-hand inclusion, with
\(h_e=1/(2b(T+1))\).

\begin{proof}[Proof of Theorem~\ref{thm:localization}]
The finite obstructions bound the distance to \(E\) uniformly. The center
formula gives \(E\subset\overline{S_M}\) for every \(M\). Since \(E\) is
closed, a fixed \(\alpha\) belonging to infinitely many sets \(S_M\)
lies in \(E\). These bounds give the Hausdorff upper estimate. For the
lower estimate take \(e=1/4\). For large \(M\) the point \(e+h_e/M\)
belongs to \(S_M\), and its nearest point in \(E\) is \(e\).
\end{proof}
\subsection{Infinitely many components in one cell}

\begin{proposition}\label{prop:loc-gap}
Let \(m\ge0\), \(q=3m+2\), and
\[
 \alpha_m=\frac{2m+1}{3m+2}=\frac23-\frac{1}{3q}.
\]
Then \(\alpha_m\in S_2\) if and only if \(m\) is even.
For even \(m\), \(A_{2,\alpha_m}\) has a unique, simple pole of
least modulus and \(S_2\) contains a right neighborhood of \(\alpha_m\).
For odd \(m\), \(a_{q+4}(2,\alpha_m)<0\).
Thus within the single cell \(1/2\le\alpha<2/3\) there are infinitely many
distinct components of \(S_2\) containing intervals.
\end{proposition}

\begin{proof}
Write \(r_m=2+\alpha_m\). For \(1\le j\le q\),
\[
 \lfloor j\alpha_m\rfloor=\lceil 2j/3\rceil-1.
\]
In fact \(j\alpha_m=2j/3-j/(3q)\), with the decrement in
\((0,1/3]\), and the unperturbed fractional parts lie on the grid
of step \(1/3\). Define \(g_0=0\) and
\(g_j=2j+\lceil2j/3\rceil-1\) for \(j\ge1\). The jumps
\(g_{j+1}-g_j\), starting at \(j=0\), consist of an initial \(2\)
followed by repetitions of \(3,2,3\). The first \(q\) jumps at \(r_m\)
agree with these, and repeat with period \(q\) at \(r_m\).
At index \(q\equiv2\pmod3\) the infinite reference sequence has
tail \(2,3,3,2,3,3,\ldots\). Consequently the polynomial \(D_q(z)\)
of its first \(q\) signed jumps satisfies
\[
 (1+z^3)D_q(z)=P_0(z)-(-z)^q(2-3z+3z^2),\qquad
 P_0(z)=2-3z+2z^2-z^3=(1-z)(2-z+z^2).
\]
Indeed, the infinite signed-jump series is \(P_0(z)/(1+z^3)\),
and subtracting its tail gives the identity including \(q=2\).
Now put
\[
 T=\frac{1+z}{P_0(z)},\qquad Y=(1+z^3)T,\qquad
 H=\frac{2-3z+3z^2}{P_0(z)}=1+z^2T,\qquad w=(-z)^q .
\]
The reciprocal of the floor series is therefore
\begin{equation}\label{eq:loc-components}
 A_{2,\alpha_m}(z)
    =\frac{(1+z)(1-w)}{D_q(z)}
    =Y\,\frac{1-w}{1-wH}.
\end{equation}

The coefficients \(t_n=[z^n]T\) are positive. Indeed,
\[
 T=\frac1{1-z}-\frac{1-z}{2-z+z^2}.
\]
For the coefficients \(e_n\) of the last fraction,
\(e_0=1/2,\ e_1=-1/4,\ e_2=-3/8\), and
\(e_{n+2}=(e_{n+1}-e_n)/2\). Induction gives
\(|e_n|\le3/8\) for \(n\ge1\); in particular \(t_n=1-e_n>0\).
For even \(q\), \eqref{eq:loc-components} becomes
\[
 Y\left(1+\frac{z^q(H-1)}{1-z^qH}\right),
\]
which has strictly positive coefficients since \(H-1=z^2T\) and \(Y\)
is strictly positive coefficientwise. On \((0,1)\), \(z^qH(z)\)
increases strictly from zero to infinity. Its support contains
\(q,q+2,q+3\), whose greatest common divisor is one. The triangle
inequality, with equality at a point of the first zero circle possible
only on the positive real axis, gives a unique simple zero
\(\rho\in(0,1)\) of least modulus of \(1-z^qH\). The numerator
\(Y(\rho)(1-\rho^q)\) is positive. Choose \(R\) strictly between
\(\rho\) and the modulus of any other pole, with \(R<1\).
As the parameter tends to \(r_m\) from the right the floor series
and its derivative converge uniformly on \(|z|\le R\).
Rouch\'e's theorem and subtraction of the resulting simple pole give
\(a_n=K_{\alpha}\rho_{\alpha}^{-n}+O(R^{-n})\), uniformly near
\(\alpha_m\), with \(K_{\alpha}\) tending to a positive constant.
This proves positivity for a common tail. The earlier coefficients
stabilize by right continuity of each floor.

For odd \(q\ge5\), expansion through degree \(q+4<2q\) instead gives
\[
 a_{q+4}(2,\alpha_m)=[z^{q+4}]Y-[z^2]YT.
\]
Since \(q+4\) and \(q+1\) are positive, the bound on \(e_n\) gives
\([z^{q+4}]Y=t_{q+4}+t_{q+1}\le11/4\). The other term is
\([z^2]T^2=47/16\) from
\((t_0,t_1,t_2)=(1/2,5/4,11/8)\). Thus \(a_{q+4}\le-3/16\).
The \(\alpha_m\) increase strictly to \(2/3\), so the excluded odd
indices separate infinitely many included right-hand intervals.
\end{proof}

The same rational accumulation point permits a classification of real
slopes in the full cell.

\begin{theorem}\label{thm:two-cells}
Let \(\alpha_m=(2m+1)/(3m+2)\) as above and
\(\alpha_m\le\alpha<\alpha_{m+1}\).
If \(m\) is odd, then \(a_{3m+6}(2,\alpha)\le-3/16\).
If \(m\) is even, then \(\alpha\in S_2\).
Thus on \([1/2,2/3)\), membership in \(S_2\) is equivalent to
the parity condition \(m\equiv0\pmod2\).
\end{theorem}

\begin{proof}
Put \(q=3m+2\) and \(L=(2-3\alpha)^{-1}=q+3v\), \(0\le v<1\).
Comparing with the reference sequence \(g_j\) in the preceding proof gives
\[
 g_j-\lfloor j(2+\alpha)\rfloor
   =\#\{k\ge1:j>kL,\ j\equiv-k\pmod3\}\qquad(j\ge1).
\]
Indeed \(j\alpha=2j/3-j/(3L)\). One crosses an integer below
\(\lceil2j/3\rceil-1\) exactly at the indicated levels, with a strict
inequality at the moving endpoint. For a fixed level \(k\) the least
eligible \(j\) is \(kq+3\lfloor kv\rfloor+3\), since \(kq\equiv-k\pmod3\).
Summing each resulting progression with ratio \((-z)^3\) and using
the reference floor series \(1/Y\) yields
\[
 A_{2,\alpha}
 =\frac{Y}{1-T\sum_{k\ge1}(-z)^{kq+2+3\lfloor kv\rfloor}}.
\]
If \(q\) is odd, the \(k=1\) term has negative sign. All \(k\ge2\)
terms and the square of the first term start after degree \(q+4\).
This gives precisely the obstruction \(a_{q+4}\le-3/16\) established
at the left endpoint.

Now suppose \(q\) is even. Write \(h=q+2\) and let
\[
 N=\sum_{\substack{k\ge2\\\lfloor kv\rfloor\ {\rm odd}}}
       z^{(k-1)q+3\lfloor kv\rfloor},\qquad
 E_+=\sum_{\substack{k\ge2\\\lfloor kv\rfloor\ {\rm even}}}
       z^{(k-1)q+3\lfloor kv\rfloor}.
\]
The denominator is \(1-z^hT(1+E_+-N)\). Factor it as
\[
     G\,[1-z^h(S+TE_+/G)],\qquad
     G=1-z^h T/3,\qquad S=T(2/3-N)/G .
\]
Here \(1/G\) has nonnegative coefficients. It suffices to show that
\(S\) has nonnegative coefficients, since \(Y\) has strictly positive
coefficients.

We establish this for \(q\ge26\). Write \(s_n=[z^n]S\), and set all
negatively indexed coefficients to zero. For \(n=h+j\),
\begin{equation}\label{eq:loc-cell-ind}
 s_n=\frac23t_n-\sum_{a\in\operatorname{supp} N}t_{n-a}
                       +\frac13\sum_{i=0}^{j}t_i s_{j-i}.
\end{equation}
The delays in \(N\) are at least \(h+1\) and separated by at least \(q\).
Thus \(s_n\ge1/3\) for \(0\le n\le h\).
We shall prove that the same lower bound holds thereafter, with the
two exceptions \(n=h+2,h+3\), where we prove positivity.
The recurrence for \(e_n=1-t_n\) gives
\(e_{11}=-1/4096,\ e_{12}=-91/8192\), hence
\(t_n\ge63/64\) for \(n\ge11\).

For \(1\le j\le q\), the only possible delay at or before \(h+j\)
is \(h+1\), from \(k=2\). The convolution in
\eqref{eq:loc-cell-ind} uses \(s_\ell=(2/3)t_\ell\) for \(\ell\le j\).
Consequently
\[
 s_{h+j}\ \ge\ \frac{21}{32}+
                     \frac29[z^j]T^2-t_{j-1}.
\]
For \(j=1,2,3\) the right-hand side takes the respective values
\(125/288,\ 17/288,\ 9/32\). Its minimum for \(4\le j\le17\)
is \(19/24\), attained at \(j=4\); this finite calculation uses
\(t_i=1-e_i\) and the displayed two-term recurrence for \(e_i\).
For \(j\ge18\) the bound
\([z^j]T^2\ge(j+1)/4\), together with \(t_{j-1}\le11/8\), suffices.

For \(j\ge q+1\) continue by induction. At most \(1+(j-1)/q\)
negative delays contribute in \eqref{eq:loc-cell-ind}.
The partial sum of \(t_0,\ldots,t_j\) is at least \(j+1/2\):
indeed \(\sum_{i=0}^j e_i=[z^j](2-z+z^2)^{-1}\), whose absolute value
is at most \(1/2\) by the same two-term recurrence, starting at
\(1/2,1/4\). Omitting the two possible exceptions costs at most
\(2(11/8)\) in this sum. Hence
\[
 s_{h+j}\ \ge\ \frac{21}{32}
 -\frac{11}{8}\left(1+\frac{j-1}{q}\right)+\frac{j-9/4}{9}.
\]
For \(q\ge26\) the right-hand side increases with \(j\); at \(j=q+1\)
it is at least \(21/32\). This closes the induction.
For \(q=8,14,20\), Lemma~\ref{lem:smallcells} proves the same
coefficientwise bound \(S\ge0\) by a finite initialization and
induction. Lemma~\ref{lem:firstcell} treats the remaining cell
\(q=2\), namely \([1/2,3/5)\).
\end{proof}
\begin{lemma}\label{lem:smallcells}
Let \(q\in\{8,14,20\}\), \(h=q+2\), and \(0\le v<1\). Put
\[
  \mathcal N=\{(k-1)q+3\lfloor kv\rfloor:
                 k\ge2,\ \lfloor kv\rfloor\text{ odd}\},\qquad
  S(z)=\frac{T(z)(2/3-\sum_{j\in\mathcal N}z^j)}{1-z^hT(z)/3}.
\]
Then every coefficient \(s_n=[z^n]S(z)\) is positive.
\end{lemma}

\begin{proof}
Put \(A=3q+40\) and \(B=2(A+h)+4\). We first certify
\(s_n>1/16\) for \(0\le n\le B\), and \(s_n\ge24/q\) for
\(A\le n\le B\), by the recurrence
\[
  s_n=\frac{2t_n}{3}-\sum_{\substack{j\in\mathcal N\\j\le n}}t_{n-j}
       +\frac13\sum_{i=0}^{n-h}t_i s_{n-h-i}.
\]
Here \(t_0=1/2,\ t_1=5/4\) and
\(t_n=1+(t_{n-1}-t_{n-2})/2\) for \(n\ge2\).
Only the floors with \(k\le K=1+\lfloor B/q\rfloor\) can enter
these coefficients. They are constant on each half-open interval
between successive reduced fractions of denominator at most \(K\).
For each left endpoint \(v=a/b<1\), start a list
\(f_n=2t_n/3\) for \(0\le n\le B\).
For each \(2\le k\le K\) with \(\ell=\lfloor ka/b\rfloor\) odd,
put \(j=(k-1)q+3\ell\) and subtract \(t_{n-j}\) from each
\(f_n\) for \(j\le n\le B\).
Then, in increasing order of \(n\), set
\(s_n=f_n+\frac13\sum_{i=0}^{n-h}t_i s_{n-h-i}\).
The table gives the minima over all cells. The last column rounds its
minimum down to an integer. The script \texttt{smallcells.py} performs
the computation with integers by scaling each coefficient of degree
\(n\) by \(6^{n+1}\).
\[
\begin{array}{ c r r r r c r }
q&A&B&K&\text{cells}&\min_{0\le n\le B}s_n&
                     \lfloor\min_{A\le n\le B}s_n\rfloor\\ \hline
8  &64 &152&20&128&\frac{2833}{36864}&173\\
14 &82 &200&15&72 &\frac{165721}{2359296}&196\\
20 &100&248&13&58 &\frac{10485217}{150994944}&219
\end{array}
\]
To continue past \(B\), suppose the bounds \(s_n>0\) and
\(s_n\ge24/q\) for \(n\ge A\) hold through the preceding degree.
The sum over \(\mathcal N\) has at most \(n/q\) terms because
its \(k\)-th index satisfies \(j\ge(k-1)q\) for \(k\ge2\).
The estimates \(1/2\le t_i\le11/8\) hold for all \(i\).
At least \(n-h-A+1\ge n/2\) terms in the convolution contain an
\(s_{n-h-i}\ge24/q\), and every other summand is nonnegative.
Consequently
\[
 s_n\ \ge\ \frac{1}{3}\frac{n}{2}\frac12\frac{24}{q}
                 -\frac{11n}{8q}
        = \frac{5n}{8q}\ \ge\ \frac{24}{q}.
\]
This closes the induction.
\end{proof}
\begin{lemma}\label{lem:firstcell}
For \(1/2\le\alpha<3/5\), all the coefficients of \(A_{2,\alpha}\)
are strictly positive.
\end{lemma}
\begin{proof}
Set \(B=(1+z)^2 F_{2+\alpha}(-z)=\sum b_nz^n\) and \(C=(1+z)^2\).
Here \(b_0=2\) and \(|b_n|\le1\) in every subsequent degree
by the jump formula of Section~\ref{sec:localization}.
We give a rational certificate using \(K=48\), \(N=100\), and \(R=83/100\).
Cut the interval at every reduced fraction of denominator at most \(101\).
The floors \(\lfloor j\alpha\rfloor\) for \(1\le j\le101\) are constant
on each resulting half-open interval, including its left endpoint.
These determine \(b_0,\ldots,b_N\).

On each interval let \(u_n=[z^n](1/B)\), \(\lambda=u_K/u_{K-1}\), and
let \(P\) be the truncation of \((1-\lambda z)/B\) through degree \(K\).
Thus \(PB=1-\lambda z+E\), with \(E\) of order at least \(K+1\).
Writing \(P_j=[z^j]P\), the following rational number bounds
\(\sum_{n\ge0}|[z^n]E|R^n\) for every parameter in the interval:
\[
 U=\sum_{n=K+1}^{N}R^n\left|\sum_{j=0}^{K}P_j b_{n-j}\right|
     + \frac{R^{N+1}}{1-R}\sum_{j=0}^K|P_j|.
\]
Indeed all undetermined factors \(b_{n-j}\) needed in the tail have
index at least one and absolute value at most one.
The exact checks over the 314 intervals give
\begin{gather*}
 u_{K-1}>0,\qquad \lambda R-1-U>1/100,\qquad
 a_j>0\quad(0\le j\le K+2),\\
 a_{K+2}R^{K+2}\ge\max_{0\le j<K+2} a_jR^j .
\end{gather*}
For reproducibility these checks are implemented in
\texttt{firstcell.py}. They require only integer convolution and
rational arithmetic: initialize \(v_0=1\) and use
\[
 v_n=-\sum_{j=1}^n 2^{j-1}b_jv_{n-j},\qquad
 u_n=v_n/2^{n+1},\qquad a_n=u_n+2u_{n-1}+u_{n-2},
\]
with zero for negative subscripts.

The identity \((1-\lambda z+E)A_{2,\alpha}=CP\) is now decisive.
In degrees \(n>K+2\) its right side vanishes.
If the previous weighted coefficients are positive and
\(a_{n-1}R^{n-1}\) is their maximum, convolution gives
\[
 a_nR^n\ge(\lambda R-U)a_{n-1}R^{n-1}>a_{n-1}R^{n-1}.
\]
This preserves positivity and the maximum condition at every step.
\end{proof}
\section{A finite test for strict alternation at every rational slope}

\begin{theorem}\label{thm:rationalsigns}
For every rational \(r\ge1\) there is a terminating exact test for
\((-1)^nc_n(r)>0\) at every \(n\). For nonintegral \(r\) the
periodic jump polynomial has only simple roots and exactly one
irreducible noncyclotomic factor. Each interior real root is alone on
its circle of modulus. Consequently a strictly alternating rational
parameter always has a unique simple dominant negative pole.
\end{theorem}

\begin{proof}
Write \(r=M+a/q\), \(1\le a<q\), \(\gcd(a,q)=1\), and put \(d=q-1\).
The periodic jump numerator is
\[
 D(z)=\sum_{j=0}^{d} d_jz^j,\qquad
 d_j=M+\lfloor(j+1)a/q\rfloor-\lfloor ja/q\rfloor .
\]
All coefficients belong to \(\{M,M+1\}\), the endpoints are
\(d_0=M\), \(d_d=M+1\), and \(d_j=d_{d-j}\) for \(0<j<d\).
The symmetry follows from
\(\lfloor(q-k)a/q\rfloor=a-1-\lfloor ka/q\rfloor\) for \(0<k<q\).
For \(P^*(z)=z^{\deg P}P(1/z)\) this gives
\begin{equation}\label{eq:jump-reciprocal-difference}
                   D-D^*=z^d-1 .
\end{equation}

We use the factor-reversal device of Ljunggren (see \cite[Section~4]{sawin}).
The two consecutive coefficient values and the symmetry of the interior
coefficients make the following reconstruction possible.
Take any factorization \(D=AB\) in \(\mathbb Z[z]\) and set
\(G=AB^*=\sum_{j=0}^{d}g_jz^j\); both factor endpoints are
nonzero. Because \(G(1)=D(1)\) and \(GG^*=DD^*\), equating the
central product coefficients gives
\(\sum g_j^2=\sum d_j^2\). Therefore
\[
     \sum_{j=0}^{d}(g_j-M)(g_j-M-1)
       =\sum_{j=0}^{d}(d_j-M)(d_j-M-1)=0 .
\]
Each summand on the left is a nonnegative integer. Thus
\(g_j\in\{M,M+1\}\) for every \(j\). The constant product
coefficients give \(g_0g_d=M(M+1)\). After possibly reversing
\(G\), we may assume \(g_0=M,g_d=M+1\).
For \(1\le k\le\lfloor d/2\rfloor\), compare the correlations
of lag \(d-k\), namely \(\sum_{j=0}^k g_jg_{j+d-k}\) and the
corresponding sum for \(D\). Assuming the previous outer pairs
agree, this reduces to
\[
         M g_{d-k}+(M+1)g_k=(2M+1)d_k .
\]
The right side is an extreme possible value of the left side, so both
unknown coefficients must equal \(d_k\). The same equation applies
when \(k=d-k\). Induction reconstructs the whole word, also for
\(d=1\) when only the endpoints are present. Before our possible
reversal, \(G\) therefore equalled \(D\) or \(D^*\). By polynomial
cancellation \(B=B^*\) or \(A=A^*\), respectively. The evaluation at
one in this argument fixes the sign.

The polynomial \(D\) is primitive, and \(D(1)>0\). At least one
irreducible factor \(U\) is nonreciprocal up to a constant sign,
since \(D\ne D^*\) and no factor vanishes at one. Choose this factor
as \(A\) above. The quotient \(Q=D/U\) is reciprocal by the
factorization argument and therefore divides \(D-D^*=z^d-1\).
It follows that \(Q\) is, up to sign, a product of distinct cyclotomic
polynomials. It cannot contain \(U\), since every irreducible factor
of \(z^d-1\) is reciprocal up to sign. Thus \(D=QU\) has only simple
roots, and \(U\) is its only noncyclotomic irreducible factor.

The polynomial \(U\) cannot have the form \(V(z^s)\) for an integer
\(s\ge2\). Otherwise \(U^*=V^*(z^s)\) and \(z^s-1\) divides
\(U-U^*\). Since \(z^d-1=Q(U-U^*)\), we obtain \(s\mid d\).
Both \(z^d-1\) and \(U-U^*\) would then be polynomials in \(z^s\).
Their quotient \(Q\), being a polynomial, would also be a polynomial
in \(z^s\), as one sees by invariance under multiplication of \(z\)
by a primitive \(s\)-th root of unity. Then \(D\) would have this
form, contrary to \(d_1\ne0\). The theorem of Ferguson~\cite{ferguson}
says that if an irreducible integral polynomial has \(s\) roots on a
circle centered at zero, including a real root, it is a polynomial in
\(z^s\). Consequently any real root of \(U\) is the only root of
\(U\) on its circle. The roots of \(Q\) are all on the unit circle.

Here is the exact test. Integer slopes give \(c_3=0\). Otherwise
the product of the root moduli of \(D\) equals \(M/(M+1)<1\).
For the sign-adjusted generating function write
\[
   \sum_{n\ge0}(-1)^nc_n z^n=\frac{N(z)}{P(z)},\qquad
   P(z)=D(-z),\qquad N(z)=(1+z)(1-(-z)^q).
\]
Its smallest pole modulus \(R\) is strictly less than one since all
numerator zeros are on the unit circle. If \(R\) is not itself a
root of \(P\), Pringsheim's theorem excludes strict alternation.
Otherwise \(R\) is a simple root and all other roots of \(P\) have
strictly larger modulus by the preceding argument. Put
\[
 b_\zeta=-\frac{N(\zeta)}{\zeta P'(\zeta)}\qquad(P(\zeta)=0).
\]
In particular \(b_R>0\): the rational function is positive on
\([0,R)\) since \(N\) and \(P\) are positive at zero and neither
vanishes before \(R\); the pole at \(R\) is simple. A partial-fraction
expansion has polynomial part of degree at most two. Hence for every
\(n\ge3\),
\[
   R^n(-1)^n c_n
      \ \ge\ b_R-\sum_{\zeta\ne R}|b_\zeta|(R/|\zeta|)^n .
\]
Using algebraic real-root isolation, or isolation of the real and
imaginary parts of complex algebraic roots, choose rationals
\(0<b<b_R\), \(E>\sum_{\zeta\ne R}|b_\zeta|\) and
\(\max_{\zeta\ne R}(R/|\zeta|)<h<1\), with the empty maximum
understood as zero. Increment \(K\ge3\) until \(Eh^K<b\). Every
coefficient of index at least \(K\) then has the required strict sign.
The remaining indices are checked by finite rational series inversion.
All root comparisons, isolations and strict bounds in the test
terminate, including when \(P\) is linear.
\end{proof}

\paragraph{Implementation using rational arithmetic.}
The script \texttt{rational\_signs.py} uses the coefficient induction
of Lemma~\ref{lem:firstcell} to implement the decision without
complex algebraic arithmetic. Here \(P,N\) denote the denominator and
numerator just defined. It checks the actual coefficients as it
increases the truncation degree \(k=2,4,8,\ldots\); a nonpositive
coefficient gives a negative answer immediately. Otherwise put
\(u_n=[z^n](1/P)\), and, when it is defined and positive,
\(\lambda_k=u_k/u_{k-1}\). Let \(V_k\) be the truncation of
\((1-\lambda_k z)/P\) through degree \(k\) and
\(E_k=V_kP-(1-\lambda_k z)\).
Test radii \(R_j=(1+2^{-j})/\lambda_k\) for
\(1\le j\le1+\lfloor\log_2 k\rfloor\).
If the coefficient norm \(\sum_n|[z^n]E_k|R_j^n\) is less than
\(\lambda_kR_j-1\), and the last term of the positive prefix through
degree \(k+\deg N\) is a maximum after weighting by \(R_j^n\), the
induction applies to \((1-\lambda_k z+E_k)A=V_kN\).

To see termination in the positive case, the theorem gives a unique
simple pole of \(1/P\) at \(1/\lambda>0\) of smallest modulus. Choose
\(S>1/\lambda\) strictly inside the next pole circle, taking any such
\(S\) if there is no other pole. Then
\(u_n=b\lambda^n+O(S^{-n})\) with \(b\ne0\), giving
\(\lambda_k-\lambda=O((\lambda S)^{-k})\).
Fix \(j\) so \((1+2^{-j})/\lambda<S\), and choose \(R'\) strictly
between these last two numbers. For large \(k\), \(R_j<R'\). The
degree-\(k\) truncations of \((1-\lambda z)/P\) converge in absolute
coefficient norm at radius \(R'\); replacing \(\lambda\) by
\(\lambda_k\) changes them by \(O((R'/S)^k)\), from the bound on
\(u_n\). Thus the residual norm tends to zero. The positive signed
coefficients have \(a_{n+1}/a_n\to\lambda\), so their weighted ratios
exceed \(1+\varepsilon\) on a common tail for these \(R_j\) and large
\(k\). The last weighted term eventually exceeds the finite initial
maximum. This proves that a certificate is found.
\subsection{Irrational slopes with sufficiently accurate lower approximants}

\begin{theorem}\label{thm:approx}
Let \(r>1\) be irrational. Suppose there are infinitely many reduced
fractions \(p/q\) with \(0<r-p/q<q^{-6}\). Then \(F_r\) has a zero
in the open unit disk. All its zeros in that disk are simple, and no
real zero in the disk has the same modulus as another zero.
For these slopes there is a terminating strict-alternation test with
access to arbitrarily accurate rational enclosures of \(r\).
\end{theorem}

\begin{proof}
Set \(M=\lfloor r\rfloor\). For sufficiently large \(q\) in the
hypothesis, \(M=\lfloor p/q\rfloor\). Let \(J=(1-z)F_r\) and
\(J_q=D_q(z)/(1-z^q)=(1-z)F_{p/q}\), where \(D_q\) has degree
\(d=q-1\), constant coefficient \(M\), and leading coefficient \(M+1\).
For \(1\le j\le L=q^5\) we have \(j(r-p/q)<1/q\), so
\(\lfloor jr\rfloor=\lfloor jp/q\rfloor\), including when \(q\mid j\).
The first \(L\) jump digits agree and the remaining digits differ by
at most one. In particular
\begin{equation}\label{eq:approx-digits}
         |J(z)-J_q(z)|\le t^L/(1-t)\qquad (|z|\le t<1).
\end{equation}

First \(D_q\) has at least one root of modulus at most
\((M/(M+1))^{1/d}\), by its endpoint coefficients. There is a constant
\(c>0\), depending only on \(M\), such that this bound is at most
\(1-c/q\) for all large \(q\); for example take
\(c=\tfrac12\log((M+1)/M)\). Choose
\[
        1-c/(2q)\le t_q\le1-c/(4q)
\]
at distance at least \(c/(16q^2)\) from every root modulus of \(D_q\).
The intervals around the \(d\) moduli excluded from this choice have
total length at most \(2dc/(16q^2)<c/(4q)\).
On \(|z|=t_q\) we therefore have
\[
 |J_q(z)|\ \ge\ \frac{M+1}{2}
            \left(\frac{c}{16q^2}\right)^d .
\]
The right side of~\eqref{eq:approx-digits} at \(t=t_q\) is at most
\((4q/c)\exp(-cq^4/4)\), smaller than the last display for large \(q\).
Rouch\'e's theorem gives \(J\) at least one zero in \(|z|<t_q\).

We record a separation bound uniform in these rational approximants.
All roots \(z_i\) of \(D_q\) have modulus at most two by Cauchy's
root bound. The integral polynomial
\[
 E_q(y)=\operatorname{Res}_z\bigl(D_q(z),z^d D_q(y/z)\bigr)
       =(M+1)^{2d}\prod_{i,j}(y-z_i z_j)
\]
has degree \(d^2\). Its primitive squarefree part has degree \(D\le q^2\),
positive leading coefficient \(A\le(M+1)^{2q}\), and all its roots
have modulus at most four. For a squarefree integral polynomial with
these bounds, integrality of the nonzero discriminant gives
\[
     |\beta-\gamma|
       \ \ge\ A^{\,1-D}8^{\,1-D(D-1)/2}
       \ \ge\ \exp(-C_M q^4)
\]
for any two distinct roots \(\beta,\gamma\). Indeed, bound every
other pairwise difference in the discriminant by eight.
Increasing \(C_M\) gives the same lower bound for distinct roots of
\(D_q\): this polynomial is squarefree by
Theorem~\ref{thm:rationalsigns}, has degree \(d\), and satisfies
the same size bounds. Each \(|z_i|^2=z_i\overline{z_i}\) is a root of
\(E_q\).

To compare zeros in a fixed compact subdisk, suppose \(\xi\) is
a zero of \(J\) of multiplicity \(m\ge1\). Take a fixed
\(t\in(|\xi|,1)\). For sufficiently small \(\delta>0\),
\(|J(z)|\ge b\,\delta^m\) on \(|z-\xi|=\delta\) for some fixed
\(b>0\), by its local factorization. Taking
\(\delta_q=\exp(-|\log t|q^5/(2m))\), the disk
\(|z-\xi|\le\delta_q\) lies in \(|z|<t\) for large \(q\) and
the lower bound dominates~\eqref{eq:approx-digits}. Hence \(D_q\)
has exactly \(m\) roots in that disk, counted with multiplicity.
They are distinct by Theorem~\ref{thm:rationalsigns}. For \(m>1\)
their distances would be at most \(2\delta_q<\exp(-C_Mq^4)\)
for large \(q\), a contradiction. Thus \(m=1\).

Next suppose distinct zeros \(\xi,\gamma\) of \(J\) have
\(|\xi|=|\gamma|<1\) with \(\xi\) real. A positive real zero is
impossible since \(J\) has positive coefficients. Thus \(\gamma\)
is nonreal. The preceding comparison, now with \(m=1\), supplies
zeros \(u_q,v_q\) of \(D_q\) within \(O(\exp(-b' q^5))\) of \(\xi,\gamma\)
for some \(b'>0\). The unique zero \(u_q\) in its conjugation-invariant
disk is real; \(v_q\) is nonreal. For large \(q\) both lie strictly
inside the unit disk. Theorem~\ref{thm:rationalsigns} gives
\(|u_q|^2\ne |v_q|^2\), whereas their difference is
\(O(\exp(-b' q^5))\). This contradicts separation for \(E_q\).

We finish by describing the test. The subsequent argument also
explains why a unique simple positive dominant pole gives a finite
positivity certificate whenever all signs hold. Write
\[
       A(z)=1/F_r(-z)=C(z)/B(z),\qquad C(z)=(1+z)^2 .
\]
Here \(B(0)=M\) and the other coefficients of \(B\) have absolute
value at most one by the second-difference formula. Evaluate
successive coefficients of \(A\) and halt with rejection at the
first nonpositive one. In parallel, enumerate positive integers \(k\),
rationals \(0<\rho<1\), and positive rationals \(\lambda\).
Let \(P\) be the Taylor polynomial of degree \(k\) at zero of
\((1-\lambda z)/B(z)\). Test the strict inequality
\begin{equation}\label{eq:approx-certificate}
        \|PB-(1-\lambda z)\|_\rho<\lambda\rho-1,\qquad
        \|H\|_\rho=\sum_{j\ge0}|[z^j]H|\,\rho^j ,
\end{equation}
by increasing the truncation order on all trials in parallel. For a
truncation through \(n\ge k+1\), the omitted tail of the norm is
bounded by \(\rho^{n+1}\sum_{j=0}^k|[z^j]P|/(1-\rho)\).
Also check that the first \(k+3\) coefficients \(a_j=[z^j]A\)
are positive and that \(a_{k+2}\rho^{k+2}\) is at least their
largest earlier weighted value. These checks use finitely many exact
digits and rational operations. Rational enclosures of an irrational
\(r\) determine \(\lfloor jr\rfloor\) after finitely many refinements
for each \(j\ge1\).

A successful trial proves all coefficients positive. Indeed, write
\(E=PB-(1-\lambda z)\). It vanishes through degree \(k\), and
\((1-\lambda z+E)A=PC\) has right-hand side of degree at most
\(k+2\). For \(n>k+2\), if \(a_{n-1}\rho^{n-1}\) is the largest
preceding weighted coefficient and all are positive, convolution gives
\[
        a_n\rho^n\ge
        (\lambda\rho-\|E\|_\rho)a_{n-1}\rho^{n-1}
              >a_{n-1}\rho^{n-1}.
\]
This is the induction used in Lemma~\ref{lem:firstcell}.

If the signs all hold, Pringsheim's theorem and the first part of
this proof give a unique simple positive dominant pole \(R<1\) of
\(A\). Choose a rational \(\rho\) between \(R\) and the lesser of
one and the modulus of any further pole. Then
\((1-z/R)/B(z)\) is analytic on a disk of radius greater than
\(\rho\). Its Taylor polynomials converge in \(\|\cdot\|_\rho\),
and multiplying by \(B\), whose norm is finite there, preserves
convergence. Consequently~\eqref{eq:approx-certificate} holds
strictly for \(\lambda=1/R\) and all sufficiently large \(k\).
The pole expansion gives \(a_n\sim b R^{-n}\) for a constant \(b>0\),
so \(a_n\rho^n\) eventually increases strictly and exceeds every
earlier weighted value. Choose such a \(k\). For fixed \(k\) the
polynomial \(P\) depends continuously on \(\lambda\), and the strict
inequality persists for rational \(\lambda\) sufficiently close
to \(1/R\). The enumeration therefore eventually halts with acceptance.
\end{proof}
\section{A pole criterion and its domain in parameter space}
Write \(J_r(x)=(1-x)F_r(x)\), whose coefficients are the jumps
\(\lfloor(j+1)r\rfloor-\lfloor jr\rfloor\). The functions \(F_r\)
and \(J_r\) have the same zeros in the open unit disk.

\begin{theorem}\label{thm:poles}
For \(1\le r<2\), let \(Z=\varnothing\) if \(F_r\) has no zeros in
the open unit disk. Otherwise, among its zeros of least modulus retain
those of greatest multiplicity and call the resulting set \(Z\).
The successive ratio has a
finite limit if and only if \(Z\) consists of a single point \(\xi\).
In that case \(\xi<0\) and the limit is \(1/\xi<-1\).
The same criterion applies at any \(r\ge2\) having an interior zero.
For every nonintegral rational \(r\ge1\), an interior zero exists and
the test uses finitely many exact algebraic comparisons.
\end{theorem}

\begin{proof}
For irrational \(r\in(1,2)\) with no interior zero, the conclusion is
Theorem~\ref{thm:boundary} below. Assume now that an interior zero exists.
Let \(\rho\) be the minimum modulus and \(m\) the largest multiplicity
on this circle. Choose a circle of radius \(R\in(\rho,1)\) enclosing
only the zeros of modulus \(\rho\) and containing none on its boundary.
Subtracting the principal parts of \(1/F_r\) at those zeros gives
an analytic remainder whose coefficients are \(O(R^{-n})\).
Expanding the principal parts yields
\[
 \rho^n n^{1-m}c_n=\sum_{\xi\in Z} b_\xi u_\xi^n+o(1),
 \qquad u_\xi=\rho/\xi,\qquad b_\xi\ne0 .
\]
For singleton \(Z\) this gives eventual nonvanishing and the asserted
limit. Conjugation fixes its sole point, and \(F_r(x)>0\) for
\(0\le x<1\), so that point is negative.
Conversely, if a finite limit \(L\) exists, boundedness of the left side
implies \(\rho^n n^{1-m}(c_{n+1}-Lc_n)\to0\). Hence
\(\sum_{\xi\in Z} b_\xi(1/\xi-L)u_\xi^n\to0\).
The Ces\`aro average of the squared absolute value tends to
\(\sum_{\xi\in Z}|b_\xi(1/\xi-L)|^2\), by summing the geometric
progressions for distinct frequencies. Every term vanishes. This proves
necessity, including ties between roots of unequal multiplicities.

Write \(r=M+a/q\) in lowest terms, with \(0<a<q\). The jumps have
period \(q\). Put
\[
 d_j=\lfloor(j+1)r\rfloor-\lfloor jr\rfloor,\qquad
 D(x)=\sum_{j=0}^{q-1}d_jx^j,\qquad
 \frac1{F_r(x)}=\frac{(1-x)(1-x^q)}{D(x)} .
\]
The constant and leading coefficients of \(D\) are \(M\) and \(M+1\).
The product of its root moduli is \(M/(M+1)<1\), and the numerator
cannot cancel any interior zero. Isolating the algebraic roots of
\(D\), comparing the real algebraic numbers \(\xi\bar\xi\), and
computing multiplicities by square-free factorization give the test.
For integer \(r=M\), the reciprocal is \((1-x)^2/M\) and the ratios
are eventually undefined.
\end{proof}

The rational part uses the classical ratio-limit criterion for a finite
linear recurrence \cite{fiorenza}. The root-product observation ensures
an interior pole for every noninteger rational slope in this problem.

\paragraph{A test using real roots alone.}
Let \(P(t)=t^{q-1}D(1/t)\), and let \(P_m\) be the product of its
distinct monic factors occurring with multiplicity exactly \(m\).
For a monic square-free polynomial \(G\) put
\[
 T_G(y)=\operatorname{Res}_t\!\big(G(t),\,t^{\deg G}G(y/t)\big)
       =\prod_{G(u)=G(v)=0}(y-uv),
\]
where the pairs are ordered. Take \(G\) to be the square-free part
of \(P\), made monic. The largest real zero \(s\) of \(T_G\) is the
squared maximum modulus of the roots of \(P\): every product is bounded
in modulus by this number and a conjugate pair attains it (a real root
can pair with itself). Let \(m\) be the largest index with
\(T_{P_m}(s)=0\). The order of vanishing there counts exactly the
modulus-\(\sqrt s\) roots of \(P_m\), since each such \(u\) has just one
partner \(v=\bar u\) with \(uv=s\). The limit exists precisely when
this order equals one, in which case it is \(-\sqrt s\).

\subsection{Rational endpoints and irrational slopes}
For any \(R<1\) the map \(r\mapsto F_r\) on \(|x|\le R\) is continuous
at irrational \(r\) and continuous from the right at rational \(r\).
This follows from stabilization of each individual floor and the
summable majorant \(C(n+1)R^n\) on a bounded parameter interval.
There is also a left-hand limit at every rational parameter.

\begin{proposition}\label{prop:germs}
Let \(r_0=1+a/q\in(1,2)\) be in lowest terms. The right-hand limit of
\(F_r\) at \(r_0\) has an interior zero. The left-hand limit has an
interior zero if and only if \(a>1\). In particular, the slopes to
which \(F_r\) has an interior zero include an open dense subset of
\((1,2)\) and all rational points in that interval.
\end{proposition}

\begin{proof}
Only floors with \(q\mid n+1\) change in the limit from the left,
each by one. Thus this limit, multiplied by \(1-x\), is
\[
  \frac{V(x)}{1-x^q},\qquad
  V(x)=W(x)+x^q,\qquad W(x)=D(x)-x^{q-1}.
\]
Here \(D\) is the rational jump polynomial of Theorem~\ref{thm:poles}
at \(r_0\). The polynomial \(W\) has constant and leading coefficients
one and is reciprocal of degree \(q-1\). In fact, for
\(1\le j\le q-2\) neither \(ja/q\) nor \((j+1)a/q\) is integral.
Using \(\lfloor k-y\rfloor=k-\lceil y\rceil\) gives
\(d_{q-1-j}=d_j\).
If the monic polynomial \(V\) has no interior zero, its constant term
one forces all its roots to have modulus one. Conjugation then implies
that \(V\) is reciprocal, giving \(W+x^q=xW+1\).
Consequently \(W=1+x+\cdots+x^{q-1}\). Since \(W(1)=q+a-1\), this
requires \(a=1\). Conversely \(a=1\) gives \(V=1+x+\cdots+x^q\),
whose zeros lie on the unit circle.

For \(a>1\), choose small closed disks in the unit disk surrounding
zeros of the two limiting functions and having zero-free boundaries.
Uniform convergence and Rouch\'e's theorem preserve existence of a
zero on both sides of \(r_0\). These rational points are dense, so
the union of their resulting neighborhoods is open and dense.
The right-hand statement and the rational endpoints themselves follow
from Theorem~\ref{thm:poles}.
\end{proof}

\begin{corollary}\label{cor:transcendence}
Let \(r>1\) be irrational. Every interior zero of \(F_r\) is
transcendental. If its successive ratio limit exists, it is a negative
transcendental number less than \(-1\).
In particular, the ratio limit at the golden ratio is transcendental.
\end{corollary}

\begin{proof}
At a nonzero algebraic \(x\) of modulus less than one,
Theorem~1 of Luca, Ouaknine and Worrell \cite{luca}, with
\(\beta=1/x\), \(\theta=r\), shift \(r\), and \(f(t)=t\),
implies that \(F_r(x)\) is transcendental. Thus it cannot be zero.
Theorem~\ref{thm:poles} and its extension in
Corollary~\ref{cor:allslopes} give the claimed implication.
Tan's golden-ratio limit is of this type \cite{tan}.
\end{proof}

\subsection{An explicit interval of divergence}
\begin{proposition}\label{prop:interval}
For every real \(r\in[4/3,121/90)\) the successive coefficient ratio
has no finite limit.
\end{proposition}
\begin{proof}
At \(r_0=4/3\), \(J_{r_0}(x)=(1+x+2x^2)/(1-x^3)\). For the stated
\(r\), the first thirty jump digits agree with those at \(r_0\):
for \(1\le k\le30\) one has \(0\le k(r-r_0)<1/3\), and the fractional
parts of \(kr_0\) are multiples of \(1/3\). On \(|x|\le4/5\),
\[
 |J_r(x)-J_{r_0}(x)|\le5(4/5)^{30}<7/1000 .
\]
The two zeros of its reference numerator have modulus \(1/\sqrt2<71/100\).
On the boundary circle,
\[
 |J_{r_0}(x)|\ge
 \frac{2(4/5-71/100)^2}{1+(4/5)^3}>\frac{1}{100}.
\]
On the real diameter the same function is positive and at least
\((7/8)/(1+(4/5)^3)>1/2\). Thus \(J_r\) has exactly two zeros in the
disk and neither is real. The pair is conjugate and simple.
Theorem~\ref{thm:poles} rules out a finite limit.
\end{proof}

Both ratio behaviors occur on intervals of slopes excluded from strict
alternation. Proposition~\ref{prop:interval} lies in Long's excluded
interval \([4/3,3/2)\) \cite{long}. At \(r_0=7/6\),
Theorem~\ref{thm:oscillation} and its proof give a single simple
negative dominant pole. A circle of radius strictly between its modulus
and the next pole modulus (and below one) encloses just this pole.
Right continuity and Rouch\'e's theorem preserve one simple real
pole there throughout \([7/6,7/6+\varepsilon)\) for sufficiently small
\(\varepsilon>0\). Theorem~\ref{thm:poles} gives convergence on this
interval, although \(c_3=0\) as long as \(r<5/4\).
\section{The unit-circle case for irrational parameters}

\begin{theorem}\label{thm:boundary}
For every irrational \(r>1\), put
\[
 h_n=(-1)^n\bigl(\lfloor(n+1)r\rfloor-\lfloor nr\rfloor\bigr),
 \qquad H(s)=\sum_{n\ge0}h_n e^{-sn},\qquad s>0.
\]
Then \(H(s)\ne O(s)\) as \(s\downarrow0\).
Consequently, if \(1<r<2\) is irrational and \(F_r\) has no zero in
the open unit disk, the successive coefficient ratio of \(1/F_r\)
has no finite limit.
\end{theorem}

\begin{proof}
Write \(\alpha=r-\lfloor r\rfloor\). Suppose that
\(\lvert H(s)\rvert\le B s\) for all \(0<s<s_0\).
Let \(p/q,P/N\) be consecutive simple continued-fraction convergents
of \(\alpha\), in increasing order of denominator. Let
\(\epsilon=q\alpha-p\) and \(\eta=N\alpha-P\).
We take these pairs with \(q\to\infty\), so \(q<N\),
\(0<|\eta|<|\epsilon|<1/2\), and \(\epsilon\eta<0\).
The best-approximation property gives
\(\|d\alpha\|\ge|\epsilon|\) for \(1\le d<N\), where
\(\|t\|\) denotes distance to the nearest integer.
Define the signed discrete measure
\[
 \mu_N=\sum_{0\le n<q}h_n\,\delta_{n/N}
    +\sum_{n\ge q}\bigl(h_n-(-1)^q h_{n-q}\bigr)\delta_{n/N}
    =\lambda_N+\tau_N
\]
by splitting at \(q\), with \(\delta_y\) the unit mass at \(y\).
The measure \(\lambda_N\) is supported on \([0,1]\) and has total
variation at most \(\lceil r\rceil N\).
For each \(0<u<s_0N\), the Laplace transform satisfies
\begin{equation}\label{eq:boundary-transform}
 \left|\int e^{-ux}\,d\mu_N(x)\right|
  =\left|(1-(-1)^qe^{-qu/N})H(u/N)\right|\le 2Bu/N .
\end{equation}

We describe \(\tau_N\). For \(n\ge q\) set
\(b_n=\lfloor n\alpha\rfloor-\lfloor(n-q)\alpha\rfloor-p\).
Then \(h_n-(-1)^q h_{n-q}=(-1)^n(b_{n+1}-b_n)\).
If \(\epsilon>0\), \(b_n=1\) when
\(\{n\alpha\}\in[0,\epsilon)\), and \(b_n=0\) otherwise.
If \(\epsilon<0\), \(b_n=-1\) when
\(\{n\alpha\}\in[1+\epsilon,1)\), and \(b_n=0\) otherwise.
Call \(n\) a hit when \(b_n\ne0\).
Two hits have indices differing by at least \(N\), since a smaller
difference \(d>0\) would give \(\|d\alpha\|<|\epsilon|\).
There is a hit at \(q+N\) because \(\epsilon+\eta\) lies strictly
between \(0\) and \(\epsilon\). Starting at any hit, at least one of
the steps \(N\) and \(N+q\) lands at another hit. Indeed, in signed
coordinates the hit interval is \([0,\epsilon)\) or
\([\epsilon,0)\); the two candidate displacements \(\eta\) and
\(\eta+\epsilon\) give the two adjacent representatives of the same
displacement modulo the interval length, one of which returns to
the interval. Beyond \(q+N\) the gaps between successive hits
are therefore at most \(N+q\).

Each hit \(n>q\) contributes equal signed unit masses at
\((n-1)/N\) and \(n/N\), and a possible initial hit at \(q\)
contributes at most one unpaired mass. Thus the total variations of
\(\tau_N\) are bounded on every unit interval by an absolute constant
independent of its position and of \(N\). After choosing a subsequence,
\(\tau_N\) and \(|\tau_N|\) have respective vague limits \(\nu\)
and \(\omega\) on \([0,\infty)\). On \((3,\infty)\), the atoms of
\(\nu\) have weights \(2\) or \(-2\), have mutual distances at least
one, and occur arbitrarily far to the right. To see the last assertion,
every interval of length four beyond \(3\) has a hit center in its
interior at distance at least \(1/2\) from its endpoints for all large
\(N\). Pass to a further subsequence on which that center and its sign
converge. Separation of centers prevents cancellation there.

Choose \(a\in(1/2000,1/1000)\) so that \(K=(\log2)/a\) is not
an atom of \(\omega\), which is possible since its atoms are countable.
With \(k=\lceil(\log N)/2\rceil\) introduce
\[
 T_k(y)=\sum_{j=\lceil k/2\rceil}^{k}\binom{k}{j}
              y^j(1-y)^{k-j},\qquad W_N(x)=T_k(1-e^{-ax}).
\]
Then \(0\le W_N\le1\) for \(x\ge0\). For \(x\le1\) and \(x\ge0\)
we have \(1-e^{-ax}\le1/1000\), so that
\(W_N(x)\le(2/\sqrt{1000})^k\).
As a polynomial in \(v=e^{-ax}\), \(T_k(1-v)\) has coefficient
absolute sum at most \(\sum_j\binom{k}{j}2^j\le3^k\).
For every fixed \(u>0\), equation~\eqref{eq:boundary-transform}
applies at each of \(u,u+a,\ldots,u+ka\) for sufficiently large \(N\).
It follows that
\begin{align*}
 \left|\int e^{-ux}W_N(x)\,d\mu_N(x)\right|
     &\le 2B\,3^k(u+ka)/N=o(1),\\
 \left|\int e^{-ux}W_N(x)\,d\lambda_N(x)\right|
     &\le \lceil r\rceil N(2/\sqrt{1000})^k=o(1).
\end{align*}
The binomial weak law gives \(W_N(x)\to{\bf1}_{x>K}\), uniformly
on compact sets separated from \(K\). Since \(\omega(\{K\})=0\),
the limsup of \(|\tau_N|([K-d,K+d])\) tends to zero as \(d\downarrow0\).
Vague convergence and the uniform total variation bounds on unit
intervals therefore give
\[
        \int_{(K,\infty)} e^{-ux}\,d\nu(x)=0\qquad(u>0).
\]
Indeed the integral beyond any cutoff \(L\) is bounded in absolute
value by a constant times \(e^{-uL}/(1-e^{-u})\), uniformly in \(N\).
Take the least atom \(x_0>K\), multiply the last identity by
\(e^{ux_0}\), and send \(u\to\infty\). Separation and bounded weights
force the nonzero mass at \(x_0\) to equal zero. This contradiction
proves the first assertion.

For the consequence let \(C_r=1/F_r\). It has integer coefficients
because \(F_r(0)=1\), and by assumption it is analytic on the open
unit disk. If the ratios have a finite limit \(L\), their eventual
nonvanishing and integrality imply \(|L|\ge1\); analyticity and
the ratio test imply \(|L|\le1\). If \(L=1\), the coefficients are
eventually of a fixed sign and have absolute value at least one,
so \(|C_r(t)|\to\infty\) as \(t\uparrow1\), contrary to
\(C_r(t)=1/F_r(t)\to0\). If \(L=-1\), the same argument applied
to the coefficients \((-1)^nc_n\) gives
\(\lvert C_r(-e^{-s})\rvert\ge c/s\) for some \(c>0\) and all
sufficiently small \(s>0\). But
\[
     H(s)=(1+e^{-s})F_r(-e^{-s})
          =(1+e^{-s})/C_r(-e^{-s}),
\]
which would imply \(H(s)=O(s)\). This proves the second assertion.
\end{proof}
\section{Ratio limits and oscillation at \texorpdfstring{\(M+1/q\)}{M+1/q}}

\begin{theorem}\label{thm:oscillation}
Let \(M\geq 1\) and \(q\geq 2\) be integers and put \(r=M+1/q\).
If \(q\) is even, then \(c_{n+1}(r)/c_n(r)\) converges to \(-R\),
where \(R>1\) is the unique solution of \(MR^q-R=M+1\) in that range.
If \(q\) is odd, every real number is a subsequential limit of
\(c_{n+1}(r)/c_n(r)\). In both cases \(c_n(r)\ne 0\) for all
sufficiently large \(n\).
\end{theorem}

\begin{proof}
The differences \(\lfloor(n+1)r\rfloor-\lfloor nr\rfloor\) for
\(n\geq 0\) repeat a block of \(q-1\)
copies of \(M\) followed by \(M+1\). Summing the periodic sequence gives
\[
  \sum_{n\geq 0}c_n(r)x^n
  =\frac{(1-x)(1-x^q)}{D(x)},\qquad
  D(x)=M\sum_{j=0}^{q-2}x^j+(M+1)x^{q-1}.
\]
The reciprocal polynomial \(Q(t)=t^{q-1}D(1/t)\) satisfies
\[
  (t-1)Q(t)=Mt^q+t-(M+1),\qquad Q(1)=Mq+1.
\]
Every root \(t\) of \(Q\) has \(|t|>1\). In fact, if \(|t|\leq 1\)
then \(M+1=|Mt^q+t|\leq M|t|^q+|t|\leq M+1\). Equality requires
both \(t\) and \(t^q\) to be positive real and \(|t|=1\).
The corresponding root \(t=1\) of the trinomial has already been removed.

The polynomial \(Q\) is primitive and irreducible over the rationals.
In any factorization into two positive-degree integer polynomials, the
absolute constant term of each factor would exceed its absolute leading
coefficient, by the product of its root moduli. If the latter coefficients
had absolute values \(a,b\), this would force
\[
  M+1=|Q(0)|\ \geq\ (a+1)(b+1)>ab+1=M+1.
\]
Gauss's lemma proves the assertion. Its roots are therefore simple.
Each \(1/t\) is an uncancelled pole since the numerator vanishes only
on the unit circle. Partial fractions now give, for all sufficiently
large \(n\),
\begin{equation}\label{eq:oscillation-expansion}
  c_n(r)=\sum_{Q(t)=0}B_t t^n,\qquad B_t\ne 0,\qquad
  B_{\bar t}=\overline{B_t}.
\end{equation}

For even \(q\), the function \(u\mapsto Mu^q-u\) is strictly increasing
on \([1,\infty)\) and takes the value \(M+1\) at some \(R>1\).
Then \(-R\) is a root of \(Q\). Every root satisfies
\[
   M|t|^q=|M+1-t|\leq M+1+|t|,
\]
so \(|t|\leq R\), with equality only at \(t=-R\).
Equation~\eqref{eq:oscillation-expansion} yields
\(c_n(r)\sim B_{-R}(-R)^n\), proving the even case, including \(q=2\).

Suppose \(q\) is odd, hence \(q\geq 3\). The trinomial is strictly
increasing on the real line, so \(Q\) has no real root.
At fixed modulus \(u\), the identity
\[
   M^2u^{2q}=|M+1-t|^2=(M+1)^2-2(M+1)\operatorname{Re}t+u^2
\]
determines \(\operatorname{Re}t\). Thus precisely one conjugate pair
has maximal modulus.

We next show that distinct roots of \(Q\) have distinct \(k\)-th powers
for every \(k\geq 1\). Write \(d=q-1\) and
\[
  H(Y)=M^{d-1}Q(Y/M).
\]
This is a monic irreducible integer polynomial whose roots are \(Mt\).
For a prime \(\ell\) dividing \(M+1\), the reduction of \(H\) modulo
\(\ell\) has a simple root at \(0\), since its constant term is
\(M^{d-1}(M+1)\) and its linear coefficient is \(M^{d-1}\).
For each \(k\geq 1\) the monic polynomial
\[
   H_k(X)=\operatorname{Res}_Y\bigl(H(Y),X-Y^k\bigr)
         =\prod_{H(y)=0}(X-y^k)
\]
is the minimal polynomial of any one \(y^k\) raised to a common
multiplicity \(e\). Indeed, the Galois group permutes the roots \(y\)
transitively and hence acts transitively on their distinct \(k\)-th
powers, with equally many preimages for each power. The minimal
polynomial is monic integral because \(y^k\) is an algebraic integer.
The resultant commutes with reduction modulo \(\ell\). In the product
over the roots of the reduced \(H\), counted with multiplicities,
exactly one root has \(k\)-th power zero. Thus \(0\) is a simple root
of \(H_k\) modulo \(\ell\), forcing \(e=1\). Scaling back by \(M\)
proves the assertion for \(Q\). When \(M=1\) this argument uses
\(\ell=2\).

The Skolem--Mahler--Lech theorem~\cite{Lech1953} implies that an infinite zero set
of the recurrence in~\eqref{eq:oscillation-expansion} would contain
an infinite arithmetic progression. On a progression \(n=a+kh\)
the bases \(t^k\) are distinct. The first \(d\) consecutive values
in \(h\) would then force every coefficient \(B_t t^a\) to vanish
by invertibility of the Vandermonde matrix. Hence only finitely many \(c_n(r)\)
vanish.

Write the dominant pair as \(u e^{\pm i\theta}\), \(0<\theta<\pi\).
Since the quotient of these two roots is not a root of unity,
\(\theta/\pi\) is irrational. For some \(A>0\) and real \(\phi\),
equation~\eqref{eq:oscillation-expansion} gives
\[
   u^{-n}c_n(r)=A\cos(n\theta+\phi)+o(1).
\]
For each real \(v\) with \(\cos v\ne 0\), density of the irrational
rotation gives a subsequence \(n_j\to\infty\) for which
\(n_j\theta+\phi\to v\) modulo \(2\pi\). Along it,
\[
  \frac{c_{n_j+1}(r)}{c_{n_j}(r)}
     \longrightarrow
       u\frac{\cos(v+\theta)}{\cos v}
       =u(\cos\theta-\sin\theta\tan v).
\]
As \(v\) varies in \((-\pi/2,\pi/2)\), the last expression takes every
real value.
\end{proof}

\section{Remaining parameter questions}
There is a useful restriction on where a boundary of \(S_M\) can occur.
At an irrational \(\alpha\), failure is witnessed in a finite degree
and the relevant floors agree on a two-sided neighborhood. Hence every
irrational boundary point of \(S_M\) is itself admissible.
By Theorem~\ref{thm:radial}, \(F_{M+\alpha}\) then has a negative real
zero on its least-modulus zero circle in the unit disk. If this zero
were simple and alone on that circle, uniform convergence of the
denominators on compact subdisks, followed by pole subtraction as in
Proposition~\ref{prop:loc-gap}, would preserve positivity in a
two-sided neighborhood. Thus at an irrational boundary point the
negative zero is multiple or shares its modulus with another zero.
Theorem~\ref{thm:approx} in particular excludes every irrational with
infinitely many lower rational approximations of error \(<q^{-6}\)
from this boundary.
At rational parameters the same continuity argument applies from the
right, and Theorem~\ref{thm:rationalsigns} ensures the simple isolated
dominant pole whenever the signs alternate. Every rational verdict
therefore holds throughout a right neighborhood. The interiors of
the two verdict sets together form an open dense set of parameters.

For fixed \(M\ge2\), a description of the whole set \(S_M\) for real
slopes remains open here beyond the stated classifications. The localization constants at
an individual center need not be uniform as the center tends to \(1\).
For irrational \(r\in(1,2)\), the zero criterion specifies the outcome
in all cases. Describing its locus by explicit slope intervals, or
deciding it in finitely many operations from an arbitrary irrational
input, would be a stronger result. In particular, the criterion does
not require settling whether a zero-free irrational parameter occurs.

\paragraph{Computation and preparation.}
WENTAO TAN selected the two classification questions from earlier work and
set the scope of this follow-up. OpenAI Codex developed the proofs, drafted
and revised the manuscript, and wrote and ran the verification scripts.

The scripts in the source archive under \texttt{anc/} implement the rational tests, reproduce the
two finite certificates for Theorem~\ref{thm:two-cells}, check the
periodic jump identities against direct floor inversion, and reproduce
the bounds in Proposition~\ref{prop:interval}.
The ratio test in \verb|rational_ratio.py| uses SymPy for exact
polynomial and algebraic-number computations.
The verification driver \texttt{verify.py} also requires SymPy. The other three scripts use only the
Python standard library.

\appendix
\section{Radial limits and a necessary pole for strict alternation}

\begin{theorem}\label{thm:radial}
For every irrational \(r>1\), the alternating jump transform \(H(s)\)
of Theorem~\ref{thm:boundary} has no finite limit as \(s\downarrow0\).
Consequently, if all coefficients of \(1/F_r(-z)\) are strictly
positive, \(F_r\) has a negative real zero of smallest modulus
strictly inside the unit disk.
\end{theorem}

\begin{proof}
Retain \(h_n,q,N,p,\lambda_N,\tau_N,\mu_N\) from the proof of
Theorem~\ref{thm:boundary}. Let \(\alpha=[0;a_1,a_2,\ldots]\)
and write \(q=q_j,N=q_{j+1}\) for consecutive convergent denominators.
Put \(\theta_j=q/N\) and \(A_j=\max(1,a_1,\ldots,a_j)\). There is an
infinite subsequence on which \(A_j\le C/\theta_j\), with \(C\) fixed.
For bounded partial quotients this holds for every \(j\). For unbounded
partial quotients choose the indices at which \(a_{j+1}\) sets a new
record and use \(a_{j+1}\le N/q\). Pass to a further subsequence on
which \(\theta_j\to\theta\in[0,1]\), \((-1)^q=\sigma\) is fixed, and
\(\tau_N\) tends vaguely to a measure \(\nu\) with atoms arbitrarily
far to the right as in the preceding proof.

We first prove the following estimate on the initial block. For
\(w_j(x)=x^4(x-\theta_j)^4\) and every smooth function \(\psi\),
\begin{equation}\label{eq:initial-fourier}
   \left|\int w_j(x)\psi(x)\,d\lambda_N(x)\right|
       \le C_r\|\psi\|_{C^4([0,1])}.
\end{equation}
Here and below a constant with subscript \(r\) can depend on the
chosen bound \(C\). The first \(q\) unsigned jumps coincide with the
rational period
\[
 g_n=\lfloor r\rfloor+
 {\bf1}_{\{q-p,\ldots,q-1\}}(np\bmod q),\qquad 0\le n<q ,
\]
except possibly for a difference of one at \(n=q-1\).
Indeed \(|\alpha-p/q|<1/(qN)\) and the distance of \(kp/q\) from
an integer is at least \(1/q\) for \(1\le k<q\).
The possible endpoint change contributes at most \(\|\psi\|_\infty\)
to~\eqref{eq:initial-fourier}.

For \(0\le k<q\) write \(S_k=\sum_{n=0}^{q-1}g_ne^{-2\pi i kn/q}\)
and \(\ell=k-q/2\). We claim
\begin{equation}\label{eq:period-fourier}
        |S_k|\le C_r(A_j+2)(1+|\ell|).
\end{equation}
For \(k\ne0\) the geometric sum over the \(p\) consecutive occupied
residues gives \(|S_k|\le1/|\sin(\pi kd/q)|\), where \(pd\equiv1
\pmod q\); the determinant identity for convergents permits
\(d=\pm q_{j-1}\). The rational \(q_{j-1}/q_j=[0;a_j,\ldots,a_1]\)
has partial quotients bounded by \(A_j+1\) even if a last partial
quotient one is absorbed. Consequently
\[
 \|h q_{j-1}/q_j\|\ \ge\ \frac1{(A_j+3)|h|}
        \qquad(0<|h|<q).
\]
For completeness take consecutive convergent denominators \(b,b'\)
of this rational with \(b\le |h|<b'\). Best approximation and the
continued-fraction error formula give
\(\|h q_{j-1}/q_j\|\ge\|b q_{j-1}/q_j\|\ge1/(b+b')
\ge1/((A_j+3)b)\).
When \(0<|2\ell|<q\), we have
\(\|kd/q\|\ge\frac12\|2\ell d/q\|\), proving
\eqref{eq:period-fourier} in this case. When \(\ell=0\), \(q\) is
even and \(d\) is odd, so the sine in the denominator has absolute
value one. Finally \(k=0\) has \(|S_0|=O_r(q)\) and \(|\ell|=q/2\).

Set \(f(t)=\theta_j^8t^4(t-1)^4\psi(\theta_j t)\) for \(0\le t\le1\).
It remains to estimate the sampled Fourier coefficients
\[
 B_\ell=\frac1q\sum_{n=0}^{q-1}f(n/q)e^{2\pi i\ell n/q}.
\]
Let \(v=0\) for integer \(\ell\) and \(v=1/2\) for half-integer
\(\ell\). The periodization of \(f(t)e^{2\pi i v t}\) has its
first three derivatives continuous, with the endpoint terms zero
in four integrations by parts. Its Fourier coefficient at \(m\in
\mathbb Z\) is therefore bounded in modulus by
\(C\theta_j^8\|\psi\|_{C^4}(1+|m|)^{-4}\).
Summing these absolutely convergent coefficients over the residue
class \(m\equiv-(\ell-v)\pmod q\) gives \(B_\ell\). Since
\(|\ell|\le q/2\), the sum is
\[
     |B_\ell|\le C\theta_j^8\|\psi\|_{C^4}(1+|\ell|)^{-4}.
\]
Discrete Fourier inversion gives
\(\sum_{n=0}^{q-1}(-1)^ng_n f(n/q)=\sum_{k=0}^{q-1}S_k B_{k-q/2}\).
Equations~\eqref{eq:period-fourier} and \(A_j\le C/\theta_j\)
now give~\eqref{eq:initial-fourier}, since
\(\sum_{\ell}(1+|\ell|)^{-3}\) is bounded on either frequency lattice.

It follows from~\eqref{eq:initial-fourier} that, on a further
subsequence, \(w_j\lambda_N\) converges in distributions to a
distribution \(T\) supported on \([0,1]\). For instance choose a
countable dense set in \(C^4([0,1])\), extract a diagonal subsequence,
and extend the resulting bounded linear functional by density. Write
\(w(x)=x^4(x-\theta)^4\). The measures \(w_j\tau_N\) converge vaguely
to \(w\nu\). Their variations on \([b,b+1]\), \(b\ge0\), are
\(O((1+b)^8)\) uniformly in \(j\). Thus, for \(u>0\), the Laplace
transforms of \(w_j\mu_N\) converge to that of \(T+w\nu\), locally
uniformly in \(u\). For the compactly supported term use
\eqref{eq:initial-fourier} and compactness in \(C^4([0,1])\) of the
family \(e^{-u x}\) for \(u\) in any compact positive interval; for
the tail use exponential decay and the uniform variation bounds.

Suppose \(H(s)\to L\) is finite. The Laplace transforms of \(\mu_N\)
are \((1-\sigma e^{-\theta_j u})H(u/N)\), which converge locally
uniformly on the positive real axis to \(L(1-\sigma e^{-\theta u})\).
Applying the constant-coefficient operators \(w_j(-\partial_u)\)
and passing to the limit in distributions on \(u>0\) shows that the
Laplace transform of \(T+w\nu\) equals
\[
          w(-\partial_u)\bigl[L(1-\sigma e^{-\theta u})\bigr]=0 .
\]
The last equality uses \(w(0)=w(\theta)=0\).
Uniqueness of the Laplace transform for distributions supported in
\([0,\infty)\) gives \(T+w\nu=0\). Explicitly its Laplace transform
is holomorphic for \(\Re u>0\); vanishing on the positive axis gives
vanishing throughout that half-plane. Restricting to \(u=1+it\)
gives the zero Fourier transform of the tempered distribution
\(e^{-x}(T+w\nu)\), so the distribution itself vanishes. This
contradicts the nonzero isolated atoms of \(w\nu\) beyond \(3\).

Finally suppose all coefficients of \(C_r(-z)=1/F_r(-z)\) are
strictly positive. If \(F_r\) had no zero in the open unit disk,
\(C_r(-t)\) would be nondecreasing on \(0<t<1\), with limit in
\([1/\lfloor r\rfloor,\infty]\). This would give a finite limit of
\((1+e^{-s})/C_r(-e^{-s})=H(s)\). Hence the reciprocal series has
radius \(R<1\); Pringsheim's theorem applied after the sign change
gives a pole at \(R\) and \(F_r(-R)=0\).
\end{proof}

\begin{corollary}\label{cor:allslopes}
For every real \(r\ge1\), the successive ratio has a finite limit
if and only if \(F_r\) has a zero in the open unit disk and among the
zeros of smallest modulus exactly one has the greatest multiplicity.
When the limit exists it is \(1/\xi<-1\), with \(\xi\) this unique
zero. In particular, at every irrational parameter for which \(F_r\)
has no zero in the disk, the coefficients are neither eventually
of one weak sign nor eventually of one weak sign after alternation.
\end{corollary}

\begin{proof}
We need only handle zero-free \(F_r\) in the open disk. Integer
\(r\) has \(C_r(z)=(1-z)^2/r\), and every nonintegral rational has
an interior zero by Theorem~\ref{thm:poles}. Suppose \(r\) is
irrational and write \(\alpha=r-\lfloor r\rfloor\). Then \(C_r\)
is analytic in the disk. We claim \(\sum_{n\ge0}|c_n|=\infty\).
For each nonzero integer \(k\) set \(\zeta_k=e^{-2\pi i k\alpha}\).
Equidistribution of \(n\alpha\bmod1\), followed by Abel summation of
the resulting Ces\`aro mean, gives
\[
 \lim_{t\uparrow1}(1-t)J_r(t\zeta_k)
 =\int_{1-\alpha}^1 e^{-2\pi i k v}\,dv
 =\frac{e^{2\pi i k\alpha}-1}{2\pi i k}\ne0 .
\]
Here the jump digit is \(\lfloor r\rfloor+
{\bf1}_{[1-\alpha,1)}(\{n\alpha\})\); the constant has zero
\(k\)-th Fourier coefficient. It follows that
\(C_r(t\zeta_k)=(1-t\zeta_k)/J_r(t\zeta_k)\to0\).
Absolute summability would give a continuous extension of \(C_r\)
to the closed disk, vanishing at the dense set of \(\zeta_k\)
on its boundary. The maximum modulus principle would give
\(C_r(0)=0\), contrary to \(C_r(0)=1/\lfloor r\rfloor\).

An eventually one-signed sequence with divergent absolute sum has
\(|C_r(t)|\to\infty\) as \(t\uparrow1\), contradicting
\(C_r(t)=1/F_r(t)\to0\). If \((-1)^nc_n\) is eventually one-signed,
the same argument gives \(|C_r(-t)|\to\infty\); this would force
\(H(s)=(1+e^{-s})/C_r(-e^{-s})\to0\), contrary to
Theorem~\ref{thm:radial}. This proves both sign assertions, also
when zeros occur. A nonzero ratio limit entails one of those
eventual sign patterns, and a zero ratio limit entails absolute
summability by the ratio test. The zero-free case is exhausted.
\end{proof}

\end{document}